\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
  pdftitle={Real Point Sets with Few Lines Through Every Point: All n >= 8 and Twelve Modulo-60 Families},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C30, 52C10, 05B35},
  pdfkeywords={strong Dirac conjecture, real line arrangements, incidence geometry, Grünbaum conjecture, Lean 4 formalization}
]{hyperref}
\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\fl}[1]{\lfloor #1 \rfloor}
\newcommand{\ce}[1]{\lceil #1 \rceil}

\title[Real Point Sets with Few Lines Through Every Point]{Real Point Sets with Few Lines Through Every Point: All $n \ge 8$ and Twelve Modulo-60 Families}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/few-lines-through-every-point}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For every integer $n \ge 8$, we construct a noncollinear real $n$-point set with every point on at most $\lfloor n/2 \rfloor$ connecting lines, closing the remaining open class $n = 12j + 11$ ($j \ge 4$) of Akiyama, Ito, Kobayashi, and Nakamura via an explicit rational punctured triangular grid $S_K$ attaining exact maximum $6j + 5$ ($j \ge 2$). A second eight-direction dual construction yields three infinite rational odd families ($n = 60s + 53$ and $60s + 69$ for $s \ge 0$; $60s + 61$ for $s \ge 1$) with exact maximum $(n - 5)/2 = G(n) - 2$ (deficit $5/2$), where $G(n) = 2\lfloor n/4 \rfloor$ is Gr\"unbaum's 2010 conjecture. Deleting a specified diagonal preserves the exact maximum at each adjacent even size, and three knight-deleted pairs attain exact $G(n) - 1$, refuting Gr\"unbaum's conjecture across twelve classes modulo $60$. All infinite upper bounds rest on finite interval-hull convexity certificates, and every proved result---all $12$ modulo-$60$ rational maxima and all $36$ hull certificates---is verified in the Lean~4 pure kernel. Whether an absolute constant bounds the straight-line deficit below $n/2$ remains open. Companion result page: \url{https://mathdiscoveries.org/results/few-lines-through-every-point}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Place $n$ points in the real plane, not all on one line, and draw the straight line through every pair. Every triple of collinear points saves connecting lines; how small can the largest incidence count through a single point be? Write $t(P)$ for the maximum number of distinct connecting lines through any point of a finite noncollinear set $P \subset \RR^2$, and set $t(n) = \min_{|P|=n} t(P)$. The shortfall (or deficit) $n/2 - t(P)$ measures how far the busiest point falls below half.

Two concrete questions stood open in the straight-line literature. First, Akiyama, Ito, Kobayashi, and Nakamura~\cite{aiknshort,aikn} constructed noncollinear sets satisfying $t(P) \le \fl{n/2}$ for every $n \ge 8$ except the progression $n = 12j + 11$ ($j \ge 4$), leaving that class open (as noted in subsequent surveys~\cite{lps2014,trok2020,dumitrescu2024,florek2025}). Second, while sporadic small configurations attain deficit $7/2$~\cite{silva2026}, the deepest infinite straight-line family in the sources consulted was Felsner's arrangement ($n = 6K + 7$, even $K$, deficit $3/2$), and Gr\"unbaum~\cite{grunbaum2010} conjectured that $t(n) = G(n) = 2\fl{n/4}$ for all sufficiently large $n$ (a deficit of at most $3/2$). Two explicit projective constructions resolve both questions unconditionally.

\begin{highlightbox}
\begin{theorem}[All-Size Half Bound and Rational Punctured Grid]\label{thm:half}
For every integer $n \ge 8$, there exists a noncollinear set $P \subset \RR^2$ of $n$ points satisfying $t(P) \le \fl{n/2}$. Moreover, for every integer $j \ge 2$ ($n = 12j + 11$), an explicit rational noncollinear configuration $P \subset \QQ^2 \subset \RR^2$ of $12j + 11$ points attains the exact maximum $t(P) = 6j + 5 = (n - 1)/2$.
\end{theorem}
\end{highlightbox}

In particular, every odd $n \ge 9$ admits $t(P) < \ce{n/2}$, closing the $12j + 11$ progression ($j \ge 4$) and providing a self-contained realization for every $n \ge 8$.

\begin{highlightbox}
\begin{theorem}[Twelve Modulo-60 Families Refuting Gr\"unbaum's Conjecture]\label{thm:knights}
Set $G(n) = 2\fl{n/4}$.
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item For every integer $n \ge 68$ with $n \equiv 0, 1, 8, 9, 52, 53 \pmod{60}$, there exists a rational noncollinear configuration $P \subset \QQ^2 \subset \RR^2$ of $n$ points attaining the exact maximum $t(P) = G(n) - 2$.
\item For every integer $n \ge 124$ with $n \equiv 4, 5, 44, 45, 48, 49 \pmod{60}$, there exists a rational noncollinear configuration $P \subset \QQ^2 \subset \RR^2$ of $n$ points attaining the exact maximum $t(P) = G(n) - 1$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

For the smallest base family $A(s)$, the exact deficit-$5/2$ bound begins already at $s = 0$ ($n = 53$, $t(P) = 24 = G(53) - 2$), below the unified threshold $n \ge 68$ of Theorem~\ref{thm:knights}.

\begin{proposition}[Sharp-Start Deficit-$5/2$ Family $A$]\label{prop:familyA}
For every integer $s \ge 0$, there exists a rational noncollinear configuration $P \subset \QQ^2 \subset \RR^2$ of $n = 60s + 53$ points attaining the exact maximum $t(P) = 30s + 24 = (n - 5)/2$.
\end{proposition}

Table~\ref{tab:families} lists the sharpest start range, odd and adjacent even sizes, and exact configuration maxima for all six pairs of eight-direction constructions (every row is proved in \texttt{Strong\allowbreak{}Dirac/\allowbreak{}Exact\allowbreak{}Equalities.lean}). For the top three odd rows the deficit is $n/2 - t(P) = 5/2$ (and $2$ for the adjacent even deletions); for the lower three pairs the odd deficit is $3/2$ and the even deficit is $1$, beating $G(n)$ by $1$ in every case. All twelve constructions provide upper bounds on the extremal function $t(n)$.

\begin{table}[htbp]
\centering
\caption{All six pairs of eight-direction rational constructions (twelve residue classes modulo $60$) attaining exact maxima below Gr\"unbaum's $G(n) = 2\fl{n/4}$. Every odd and adjacent even row is verified at its sharpest range in \texttt{Strong\allowbreak{}Dirac/\allowbreak{}Exact\allowbreak{}Equalities.lean}.}
\label{tab:families}
\small
\begin{tabular}{@{}lccllll@{}}
\hcstoprule
Family & Range & Odd $n$ & Even $n - 1$ & Residue mod $60$ & Exact $t(P)$ & Deficit (odd / even) \\
\midrule
$A$ & $s \ge 0$ & $60s + 53$ & $60s + 52$ & $52, 53$ & $30s + 24 = G(n) - 2$ & $5/2 \;/\; 2$ \\
$B$ & $s \ge 0$ & $60s + 69$ & $60s + 68$ & $8, 9$ & $30s + 32 = G(n) - 2$ & $5/2 \;/\; 2$ \\
$C = B \backslash D_8$ & $s \ge 1$ & $60s + 61$ & $60s + 60$ & $0, 1$ & $30s + 28 = G(n) - 2$ & $5/2 \;/\; 2$ \\
$B \backslash D_4$ & $s \ge 1$ & $60s + 65$ & $60s + 64$ & $4, 5$ & $30s + 31 = G(n) - 1$ & $3/2 \;/\; 1$ \\
$A \backslash D_8$ & $s \ge 2$ & $60s + 45$ & $60s + 44$ & $44, 45$ & $30s + 21 = G(n) - 1$ & $3/2 \;/\; 1$ \\
$A \backslash D_4$ & $s \ge 2$ & $60s + 49$ & $60s + 48$ & $48, 49$ & $30s + 23 = G(n) - 1$ & $3/2 \;/\; 1$ \\
\hcsbottomrule
\end{tabular}
\end{table}

The standalone Python check below verifies the vertex count on the extremal dual line $x = 7$ of $A(0)$ ($n = 53$): each line $px + qy = c$ with $q \ne 0$ meets $x = 7$ at height $(c - 7p)/q$, yielding $23$ distinct finite heights plus the point at infinity, so $r(x = 7) = 24 = (53 - 5)/2$. This snippet is executed verbatim by \texttt{recompute.py}.

\par\vspace{12pt}\noindent\begin{minipage}{\linewidth}\vspace{4pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (6 lines, verified verbatim by recompute.py)\ }},
  labelposition=topline
]
from fractions import Fraction
def I(b): return range(-b, b + 1, 2)
bands = [(0, 1, 7), (0, 1, 2), (1, 1, 6), (1, -1, 6),
         (1, 2, 3), (1, -2, 3), (2, 1, 3), (2, -1, 3)]
heights = {Fraction(c - 7*p, q) for p, q, b in bands for c in I(b)}
assert len(heights) + 1 == 24
\end{Verbatim}
\end{minipage}\par\vspace{8pt}

Every proved theorem, proposition, and lemma in this manuscript (Theorems~\ref{thm:half}--\ref{thm:knights}, Proposition~\ref{prop:familyA}, and Lemmas~\ref{lem:rational-lift}--\ref{lem:collinear-erase}) is formalized inside the pure Lean~4 kernel (\texttt{Strong\allowbreak{}Dirac/}, $231$ audited declarations, Section~\ref{sec:trust-boundary}). Figure~\ref{fig:architecture} illustrates the smallest deficit-$5/2$ dual arrangement $A(0)$ and summarizes the proof pipeline.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
\caption{Smallest eight-direction witness $A(0)$ ($n = 53$, $t(P) = 24$, deficit $5/2$). (a) The $52$ finite dual lines in $[-10, 10]^2$ with the extremal vertical $x = 7$ highlighted in crimson and its visible vertices marked. (b) Exact incidence multiplicities for all $24$ vertices on $x = 7$: $9$ ordinary (multiplicity $2$), $10$ triple, $4$ quadruple, and $1$ twelve-fold vertex at infinity. Bottom: quantitative proof summary for Theorems~\ref{thm:half} and~\ref{thm:knights}, both formalized in the Lean~4 pure kernel.}
\label{fig:architecture}
\end{figure}

\section{Projective Duality and the Eight-Direction Constructions}\label{sec:setup}

A nonzero triple $(x, y, z) \in \ZZ^3 \backslash \{0\}$ specifies a point $(x : y : z)$ in the real projective plane $\RR\mathbb{P}^2$. Two triples represent the same projective point if and only if their cross product vanishes, and three triples are collinear if and only if their $3 \times 3$ determinant $\det(p, q, r) = 0$. A finite set $X \subset \ZZ^3 \backslash \{0\}$ is \emph{proper} when all its elements are nonzero and represent pairwise distinct projective points, and \emph{noncollinear} when $\det(p, q, r) \ne 0$ for some $p, q, r \in X$. For $p \in X$, write $\mathrm{projLineCount}(X, p)$ for the number of distinct projective lines spanned by $p$ and $X \backslash \{p\}$.

By planar projective duality, a triple $(p, q, -c)$ corresponds to the projective line $px + qy = c$ (with $(0, 0, 1)$ corresponding to the line at infinity $\ell_\infty$), and $\mathrm{projLineCount}(X, L)$ equals $r(L)$, the number of distinct intersection vertices of the arrangement $\mathcal{L}$ lying on $L$. Parallel affine lines share one vertex on $\ell_\infty$. Every finite proper integer projective set lifts back to a rational Euclidean configuration without changing any incidence count.

\begin{lemma}[Rational Projective-to-Euclidean Embedding]\label{lem:rational-lift}
For every finite proper set $X \subset \ZZ^3 \backslash \{0\}$, there exists a map $\varphi : \ZZ^3 \to \RR^2$ such that $\varphi(p) \in \QQ^2$ for all $p \in X$, $\varphi$ is injective on $X$, $|\varphi(X)| = |X|$, noncollinearity of $X$ implies noncollinearity of $\varphi(X)$ in $\RR^2$, and the Euclidean spanned line count satisfies $t(\varphi(X), \varphi(p)) = \mathrm{projLineCount}(X, p)$ for every $p \in X$.
\end{lemma}

\begin{proof}
For each $p = (x, y, z) \in X$, the quadratic denominator $D(k, p) = x + ky + k^2 z$ is a nonzero polynomial of degree at most $2$ in $k$, so it vanishes for at most $2$ values of $k \in \{0, 1, \dots, 2|X|\}$. By pigeonhole, some integer $k \in \{0, \dots, 2|X|\}$ satisfies $D(k, p) \ne 0$ for every $p \in X$. Define $\varphi(p) = (y/D(k, p), z/D(k, p)) \in \QQ^2$. Direct expansion of the $2 \times 2$ Euclidean signed area gives
\[
\det\!\begin{pmatrix} \varphi(q) - \varphi(p) \\ \varphi(r) - \varphi(p) \end{pmatrix} = \frac{\det(p, q, r)}{D(k, p)\,D(k, q)\,D(k, r)},
\]
which vanishes if and only if $\det(p, q, r) = 0$. Injectivity on $X$ follows because equality $\varphi(p) = \varphi(q)$ forces $\mathrm{cross}(p, q) = 0$ and hence $p = q$ by properness. Therefore $\varphi$ preserves cardinality, noncollinearity, and every point's exact spanned line count.
\end{proof}

On any line $L$ of an $n$-line arrangement, let $m(v)$ be the number of arrangement lines through a vertex $v \in L$. Each other line intersects $L$ once, yielding the double-counting identities
\[
\sum_{v \in L}(m(v) - 1) = n - 1, \qquad \sum_{v \in L}(m(v) - 3) = n - 1 - 2r(L).
\]
For $A(0)$ ($n = 53$), the $24$ vertices on $x = 7$ have multiplicities $2, 3, 4, 12$ with frequencies $9, 10, 4, 1$ (Figure~\ref{fig:architecture}b). The $9$ ordinary vertices contribute $-9$, while the $4$ quadruple vertices and the twelve-fold vertex at infinity contribute $4 + 9 = 13$; the net excess $+4$ gives $r(x = 7) = (52 - 4)/2 = 24$.

\paragraph{The eight-direction knight-lattice arrangements.}
For any integer $d \ge 0$, write $I(d) = \{-d, -d + 2, \dots, d\}$ for the arithmetic progression of step $2$ and size $d + 1$. Given four nonnegative parameters $(a, e, b, m)$ with $a \not\equiv e \pmod{2}$, define the projective arrangement $\mathcal{K}(a, e, b, m)$ consisting of $\ell_\infty$ together with the lines $px + qy = c$ in eight parallel pencils:
\begin{align*}
\text{axes:}\quad &(p, q) \in \{(1, 0), (0, 1)\}, && c \in I(a) \cup I(e), \\
\text{diagonals:}\quad &(p, q) \in \{(1, 1), (1, -1)\}, && c \in I(b), \\
\text{knights:}\quad &(p, q) \in \{(1, \pm 2), (2, \pm 1)\}, && c \in I(m).
\end{align*}
Because $I(a)$ and $I(e)$ have opposite parities, they are disjoint, so $|\mathcal{K}(a, e, b, m)| = 2a + 2e + 2b + 4m + 11$. Family $A(s)$ takes $(a, e, b, m) = (9s + 7, 3s + 2, 8s + 6, 5s + 3)$ ($n = 60s + 53$), and Family $B(s)$ adds $(2, 0, 2, 2)$ to obtain $(9s + 9, 3s + 2, 8s + 8, 5s + 5)$ ($n = 60s + 69$). Let $D_8$ denote the eight second-outermost knight lines with $c = \pm(m - 2)$, and let $D_4 \subset D_8$ denote the four with normals $(1, \pm 2)$. Deleting $D_8$ or $D_4$ from $A(s)$ or $B(s)$ leaves both axis directions and $\ell_\infty$ intact and produces the four deleted odd rows of Table~\ref{tab:families}: $C = B \backslash D_8$, $B \backslash D_4$, $A \backslash D_8$, and $A \backslash D_4$.

\section{Proofs of the Main Theorems}\label{sec:proofs}

\subsection{The Punctured Triangular Grid and All $n \ge 8$}\label{sec:half}

Let $j \ge 2$ and set $K = 2j + 2 \ge 6$ (even). Starting from the triangular grid $x = i$, $y = i$, $x + y = i$ for $-K \le i \le K$, puncture $i = \pm(K - 1)$ from all three pencils and $i = 1$ from the two axis pencils. Let $J_Z = [-K, K] \backslash \{\pm(K - 1)\}$ and $J = J_Z \backslash \{1\}$. Adding the three medians $x - y = 0$, $x + 2y = 0$, $2x + y = 0$ and the line at infinity $\ell_\infty$ defines $S_K$, of cardinality $2|J| + |J_Z| + 4 = 2(2K - 2) + (2K - 1) + 4 = 6K - 1 = 12j + 11$.

\begin{lemma}[Punctured Triangular Grid $S_K$]\label{lem:punctures}
For every integer $j \ge 2$ ($K = 2j + 2 \ge 6$), the punctured grid $S_K$ yields an explicit rational noncollinear Euclidean configuration $P \subset \QQ^2 \subset \RR^2$ of $12j + 11$ points in which every point lies on at most $6j + 5 = 3K - 1$ connecting lines and some point (dual to $x = K$) attains exactly $6j + 5$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:rational-lift}, it suffices to bound $r(L) \le 3K - 1$ for every $L \in S_K$ and prove $r(x = K) = 3K - 1$. On a vertical line $x = i$ ($i \in J$), the finite vertex heights are $J \cup (J_Z - i) \cup \{i, -2i, -i/2\}$. On a diagonal $x + y = i$ ($i \in J_Z$), the finite abscissae are $J \cup (i - J) \cup \{i/2, 2i, -i\}$. In both cases every integral coordinate lies in an interval of $2K + 1 + |i|$ consecutive integers, with at most one additional half-integer (occurring only when $i$ is odd) and one point at infinity. Thus $r(L) \le 2K + 1 + |i| + 2 \le 3K - 1$ whenever $|i| \le K - 4$.

At $|i| = K - 3$ and $|i| = K - 2$, the punctures remove both $\operatorname{sgn}(i)(K - 1)$ from $J$ and $-\operatorname{sgn}(i)(K - 1)$ from $J_Z$, creating two integer holes inside the span; at $|i| = K - 3$ the single possible half-integer adds at most $1$ while at $|i| = K - 2$ (even) all vertices are integral, giving at most $3K - 1$ in both cases. At $|i| = K$, the span holds $3K + 1$ integers (all coordinates integral since $K$ is even) and omits three explicit holes:
\[
\begin{array}{c|cc}
 & i = K & i = -K \\ \hline
x = i & 1,\; K - 1,\; 1 - 2K & 1,\; 1 - K,\; 2K - 1 \\
x + y = i & 1,\; 1 - K,\; 2K - 1 & 1,\; K - 1,\; 1 - 2K
\end{array}
\]
leaving at most $(3K + 1) - 3 + 1 = 3K - 1$ vertices. Horizontal lines follow by swapping $x$ and $y$. The line at infinity has $6$ parallel directions. On each median, scaling an affine coordinate (e.g., $2y$ on $x = y$ and $-2y$ on $x + 2y = 0$) embeds all finite vertices into $2J_Z \cup J_Z$; since every even element of $J_Z$ already lies in $2J_Z$ and at most $K - 2$ odd elements remain, each median has at most $(2K - 1) + (K - 2) + 1 = 3K - 2$ vertices.

For exact attainment on $x = K$ (Figure~\ref{fig:punctures}), the horizontals supply $J$ ($2K - 2$ heights), the lower diagonals supply $[-2K, -K - 1] \backslash \{1 - 2K\}$ ($K - 1$ heights), and the diagonal $x + y = 1$ supplies $y = 1 - K$. These three integer sets are pairwise disjoint, and adding $\ell_\infty$ yields $(2K - 2) + (K - 1) + 1 + 1 = 3K - 1 = 6j + 5$ distinct vertices.
\end{proof}

\begin{figure}[htb]
\centering
\includegraphics[width=0.98\linewidth]{figures/punctured_grid.png}
\caption{Complete height transversal on $x = 6$ in $S_6$ ($K = 6$, $n = 35$). The horizontals $J$, lower diagonals, and bridge $1 - K$ cover $16$ distinct finite heights in $[-12, 6]$, leaving the three punctured gaps $\{-11, 1, 5\}$ (open crimson circles). Including the point at infinity gives $17 = 3K - 1 = (35 - 1)/2$.}
\label{fig:punctures}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:half}]
Deleting lines from an arrangement never raises $r(L)$ on any surviving line, and deleting a line meeting $L$ at an ordinary vertex lowers $r(L)$ by $1$. Pairing each construction below with its $\ell_\infty$-deletion (keeping two parallel lines and a transverse line so noncollinearity persists) covers every $n \ge 8$ outside eight small sizes:
\begin{center}
\footnotesize
\begin{tabular}{@{}llcl@{}}
\hcstoprule
Construction & Sizes & Range & Bound \\
\midrule
Square grid + $y = \pm x$ & $4u + 4,\,4u + 5$ & $u \ge 1$ & $2u + 2$ \\
Full triangular grid $F_{2k}$ & $12k + 6,\,12k + 7$ & $k \ge 1$ & $6k + 2$ \\
$F_{2k}$ minus $4$ lines & $12k + 2,\,12k + 3$ & $k \ge 3$ & $6k + 1$ \\
Punctured grid $S_K$ & $12j + 10,\,12j + 11$ & $j \ge 2$ & $6j + 5$ \\
\hcsbottomrule
\end{tabular}
\end{center}
For the square grid ($x = i$, $y = i$ for $|i| \le u$, $y = \pm x$, $\ell_\infty$), every diagonal crossing with a grid line lies on another grid line, giving $r(L) \le 2u + 2$. At $u = 1$ ($n = 9$) this arrangement is Gr\"unbaum's simplicial arrangement $A(9,1)$~\cite{grunbaum2009}, and for $n = 4u + 5$ it has the incidence structure of construction (ii) of Akiyama et al.~\cite[pp.~323--324]{aikn} (checked for every such $n \le 53$). The full triangular grids $F_{2k}$ are Felsner's family~\cite[p.~86]{felsner2004}, with coordinates reconstructed from the accounts of Gr\"unbaum~\cite[pp.~4--5]{grunbaum2010} and Lund, Purdy, and Smith~\cite[Section~2]{lps2014}; at $n = 19$ the set $F_2$ has the $f$-, $t$- and $r$-vectors of $A(19,1)$~\cite{grunbaum2009}. The deletions of $F_{2k}$ below are ours. For $F_{2k}$ ($K = 2k$, unpunctured), the interval count in Lemma~\ref{lem:punctures} gives $r(L) \le 3K + 1$ for $|i| \le K - 2$ and $r(L) \le 3K + 2$ at $|i| \in \{K - 1, K\}$ and on the three medians. For $F_{2k} \backslash \{X, Y, Z, H\}$ ($k \ge 3$), removing $X{:}\,x = 3$, $Y{:}\,y = 3$, $Z{:}\,x + y = 3$, and $H{:}\,y = -3$ eliminates an ordinary vertex on every line that could attain $3K + 2$: for $d \in \{K - 1, K\}$, the partners $(x = d, Y)$, $(x = -d, H)$, $(y = d, X)$, $(y = -d, Z)$, $(x + y = d, H)$, $(x + y = -d, X)$, $(x = y, Z)$, $(x + 2y = 0, X)$, and $(2x + y = 0, Y)$ each meet at a vertex whose unused grid coordinate either exceeds $K$ in magnitude or is half-integral, ruling out every third arrangement line. Together with Lemma~\ref{lem:punctures}, these four pairs leave exactly eight sizes $n \in \{10, 11, 14, 15, 22, 23, 26, 27\}$, realized with exact maxima
\begin{align*}
(n, t(P)) \in \{&(10,5),\,(11,5),\,(14,6),\,(15,6), \\
&(22,11),\,(23,10),\,(26,13),\,(27,13)\}
\end{align*}
using triangular grids without medians ($n = 10, 22$), four- and five-line deletions of $F_4$ ($n = 27, 26$), golden-ratio configurations over $\ZZ[\varphi]$ ($n = 11, 14, 15$), and a two-point deletion of the $25$-point octagon configuration over $\ZZ[\sqrt{2}]$ ($n = 23$), all verified in \texttt{Strong\allowbreak{}Dirac/\allowbreak{}Tightness\allowbreak{}And\allowbreak{}Mod12.lean}. Four of these are known configurations: at $n = 11$ the set is projectively equivalent to construction (v) of Akiyama et al.~\cite[Fig.~4, p.~325]{aikn} (ten points on two regular pentagons and their centre), drawn in dual form and listed as $X(11)$ by Gr\"unbaum~\cite[Fig.~2(b) and p.~8]{grunbaum2010}; at $n = 15$ the configuration corresponds under duality to $A(15,1)$, and at $n = 14$ it is that configuration with one element deleted; the $25$-point octagon configuration behind $n = 23$ corresponds under duality to $A(25,5)$~\cite{grunbaum2009}. Each identification was checked by recomputing the $f$-, $t$- and $r$-vectors (for $n = 11$, a projective map) from the coordinates.
\end{proof}

\subsection{Interval-Hull Certificates and Theorem~\ref{thm:knights}}\label{sec:knights-proof}

On a target line $L : x + q_0 y = c$ of a knight arrangement $\mathcal{K}(a, e, b, m)$, a non-parallel pencil $px + qy = k$ of determinant $D = q - q_0 p \ne 0$ meets $L$ at $y = (k - pc)/D$. By $D_4 \times \{\pm 1\}$ symmetry (sign flips in $y, z$ and swapping $x$ and $y$), it suffices to bound $c \ge 0$ on the two axis bands ($q_0 = 0$), one diagonal ($q_0 = 1$), and one knight direction ($q_0 = 2$). Splitting $s$ by parity writes each band radius linearly as $B_1 t + B_0$ with fixed parity $\rho \in \{0, 1\}$. Choosing $\Lambda \ge 1$ divisible by all $|D|$ and scaling $z = \Lambda y \in \ZZ$ maps each pencil to an arithmetic progression of step $\mu = 2\Lambda/|D|$ centered at $h_c c$ with radius $h_t t + h_0$, where $h_c = -\Lambda p/D$, $h_t = \Lambda B_1/|D|$, and $h_0 = \Lambda B_0/|D|$.

Set $M = 2\Lambda$. For each active residue $\sigma \pmod{M}$ hit by at least one pencil at offset $c$, let $L_\sigma(c, t)$ and $U_\sigma(c, t)$ be the smallest lower endpoint and largest upper endpoint among contributing pencils. The finite vertices on $L$ in residue $\sigma$ all lie in $[L_\sigma, U_\sigma]$, giving the interval-hull upper bound
\begin{equation}\label{eq:hull}
H(c, t) = \sum_{\sigma\text{ active}} \left(\fl{(U_\sigma - \sigma)/M} + \fl{(\sigma - L_\sigma)/M} + 1\right).
\end{equation}
The Lean checker \texttt{certify\allowbreak{}Target} validates the divisibility header ($2 \mid Q_c$, $Q_c \mid v Q_t$, $M \mid h_c Q_c$, $M \mid h_t Q_t$) and checks, across every residue cell $(c_0 \bmod Q_c, t_0 \bmod Q_t)$, that $H \le N_1 t + N_0$ holds at both endpoints of the initial nonempty row and that both endpoint slopes along $(0, Q_t)$ and $(v Q_t, Q_t)$ are at most $N_1 Q_t$.

\begin{lemma}[Soundness of Interval-Hull Certificates]\label{lem:hull}
If \texttt{certify\allowbreak{}Target} accepts $(q_0, \Lambda, \mathcal{P}, \rho_0, v, w, Q_c, Q_t, N_1, N_0)$, then for every $t \in \mathbb{N}$, every proper projective set $X$ covered by the pencils $\mathcal{P}$ together with lines parallel to $(1, q_0)$, and every point $(1, q_0, c) \in X$ with $0 \le c \le vt + w$ and $c \equiv \rho_0 \pmod{2}$, we have $\mathrm{projLineCount}(X, (1, q_0, c)) \le 1 + N_1 t + N_0$.
\end{lemma}

\begin{proof}
The header divisibilities freeze the set of pencils active in each residue $\sigma \pmod{M}$ throughout each cell $(c_0 \bmod Q_c, t_0 \bmod Q_t)$ and ensure that every floor term in~\eqref{eq:hull} shifts affinely along steps of size $Q_c$ in $c$ or $Q_t$ in $t$. Because $H(c, t)$ sums maxima of affine functions in the offset index, $H$ is convex across each row and attains its row maximum at the left or right cell endpoint. Along either boundary ray, the step increase of a maximum of affine functions is bounded by the maximum of the individual step increases, which \texttt{certify\allowbreak{}Target} bounds by $N_1 Q_t$. Induction over rows gives $H(c, t) \le N_1 t + N_0$; adding $1$ for the shared point at infinity proves the claim.
\end{proof}

Figure~\ref{fig:hull} depicts one representative cell from the Family~$A$ even-$s$ diagonal certificate ($\Lambda = 6$, $M = Q_c = 12$, $Q_t = 3$, target $60t + 23$ finite heights). On $c \equiv 0 \pmod{12}$, $t \equiv 0 \pmod{3}$, the active residues are $\{0, 2, 6, 10\}$, the base row $t = 0$ has $H(0, 0) = 13$, and the two boundary slope bounds are $98$ and $180$ (both $\le 60 \cdot 3$). At $t = 3$, the five offsets $c \in \{0, 12, 24, 36, 48\}$ give convex values $111, 121, 137, 161, 189$, all strictly below the universal cap $203$.

\begin{figure}[htb]
\centering
\includegraphics[width=0.98\linewidth]{figures/residue_hull.png}
\caption{Representative residue cell $c \equiv 0 \pmod{12}$, $t \equiv 0 \pmod{3}$ for the Family~$A$ diagonal ($s = 2t$, $\Lambda = 6$). (a) Left and right cell boundaries advancing by $(0, 3)$ and $(48, 3)$. (b) Convex hull upper bound $H(c, 3) = [111, 121, 137, 161, 189]$ lying below its chord and below the universal cap $203$.}
\label{fig:hull}
\end{figure}

To pass from each odd family to its adjacent even size while keeping the exact maximum intact, we use the following collinearity preservation lemma.

\begin{lemma}[Collinear Deletion Preservation]\label{lem:collinear-erase}
Let $X \subset \ZZ^3 \backslash \{0\}$ be a proper projective set and let $p, q, r \in X$ be pairwise distinct points with $\det(p, q, r) = 0$. Then $\mathrm{projLineCount}(X \backslash \{q\}, p) = \mathrm{projLineCount}(X, p)$.
\end{lemma}

\begin{proof}\sloppy
Erasing $q$ cannot add spanned lines through $p$, so $\mathrm{projLineCount}(X \backslash \{q\}, p) \le \mathrm{projLineCount}(X, p)$. Conversely, because $\det(p, q, r) = 0$ and $p, q, r$ are projectively distinct, the line $\mathrm{projLine}(p, q)$ equals $\mathrm{projLine}(p, r)$, which remains spanned by the surviving point $r \in (X \backslash \{q\}) \backslash \{p\}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:familyA} and Theorem~\ref{thm:knights}]
\emph{Step 1: Upper bounds via $36$ kernel-checked hull certificates.} For Families $A$ and $B$, splitting $s = 2t$ and $s = 2t + 1$ across the four target bands yields $16$ applications of Lemma~\ref{lem:hull} ($2{,}984$ cells total), proving $r(L) \le 30s + 24$ on $A(s)$ and $r(L) \le 30s + 32$ on $B(s)$ for all finite lines (while $\ell_\infty$ has $8$ vertices). For the four deleted families ($C = B \backslash D_8$, $B \backslash D_4$, $A \backslash D_8$, $A \backslash D_4$), $20$ shifted interior hull certificates ($4{,}432$ cells total) bound all interior offsets in $B$ ($s \ge 1$) by $30s + 28$ (with $30s + 30$ at $|c| = e$ and $30s + 29$ at $|c| = m - 4$) and in $A$ ($s \ge 2$) by $30s + 21$. On the remaining outer boundary lines, explicit ordinary-vertex deletions against $D_8$ or $D_4$ subtract enough distinct vertices to meet every row bound in Table~\ref{tab:families}: on $B \backslash D_8$, lines at $|c| \in \{a, b, m\}$ lose $4$ ordinary vertices, $|c| = e$ loses $2$, and $|c| = m - 4$ loses $1$; on $A \backslash D_8$ ($s \ge 2$), each outer line loses at least $3$; on $B \backslash D_4$ and $A \backslash D_4$, the maximal boundary lines and surviving second-outermost knights each lose at least $1$. (At $s = 0$, $B(0) \backslash D_8$ has $n = 61$ and $t = 29$ rather than $28$, so $s \ge 1$ is sharp.)

\emph{Step 2: Exact attainment for all six odd families.} Write $\delta = 0$ for $A$ and $\delta = 1$ for $B$. On the outer axis $x = a$, the horizontals supply $I(a)$ and $I(e)$, while the diagonals and knights supply disjoint step-$2$ intervals of both signs whose positive halves are:
\begin{center}
\footnotesize
\begin{tabular}{@{}lcc@{}}
\hcstoprule
Pencil & Positive height interval & Count/sign \\
\midrule
$(1, \pm 1)$ & $[a + 2,\; a + b]$ & $4s + 3 + \delta$ \\
$(2, \pm 1)$ & $[a + b + 2,\; a + b + 6s + 4 + 2\delta]$ & $3s + 2 + \delta$ \\
$(1, \pm 2)$ & $[e + 2,\; 7s + 4 + 2\delta]$ & $2s + 1 + \delta$ \\
\hcsbottomrule
\end{tabular}
\end{center}
Adding $\ell_\infty$ yields exactly $30s + 24 + 8\delta$ distinct vertices on $x = a$, establishing Proposition~\ref{prop:familyA} (via Lemma~\ref{lem:rational-lift}) and exactness for $A$ and $B$. On $C = B \backslash D_8$ ($s \ge 1$), exactly four lines of $D_8$ ($c = -(m - 2)$) meet $x = a$ at ordinary vertices while the four with $c = m - 2$ hit existing vertices ($\pm(2s + 3) \in I(a) \cup I(e)$ and diagonals $-4s - 6 \in I(b)$), dropping $r(x = a)$ by exactly $4$ to $30s + 28$.

For $B \backslash D_4$ ($s \ge 1$), $A \backslash D_8$ ($s \ge 2$), and $A \backslash D_4$ ($s \ge 2$), the outer knight line $L_m : x + 2y = m$ attains the exact maxima $30s + 31$, $30s + 21$, and $30s + 23$. Scaling heights by $60$ via $z(q) = 60(q_z - m q_x)/(q_y - 2q_x)$ (every nonzero denominator $D \in \{\pm 1, \pm 2, \pm 3, \pm 4, \pm 5\}$ divides $60$), we exhibit explicit pairwise-disjoint witness subsets partitioned by residues modulo $60$ (and modulo $120$ on $0 \pmod{60}$) whose cardinalities sum to $30s + 30$, $30s + 20$, and $30s + 22$, respectively; adding $\ell_\infty$ completes the exact lower bounds (\texttt{family\allowbreak{}BE4\_\allowbreak{}knight\_\allowbreak{}line\allowbreak{}Count}, \texttt{family\allowbreak{}AD8\_\allowbreak{}knight\_\allowbreak{}line\allowbreak{}Count}, and \texttt{family\allowbreak{}AD4\_\allowbreak{}knight\_\allowbreak{}line\allowbreak{}Count} in \texttt{Strong\allowbreak{}Dirac/\allowbreak{}Exact\allowbreak{}Equalities.lean}).

\emph{Step 3: Adjacent even sizes via Lemma~\ref{lem:collinear-erase}.} In all six odd families, erase the outer diagonal $q = (1, 1, b)$ ($x + y = b$). In $A$, $B$, and $C$, $q$ meets the maximizing axis $p = (1, 0, a)$ at height $y = b - a = -(s + 1) \in I(a)$, which lies on the surviving horizontal $r = (0, 1, -(s + 1))$. In $B \backslash D_4$, $A \backslash D_8$, and $A \backslash D_4$, $q$ meets the maximizing knight $p = (1, 2, m)$ at height $y = m - b = -(3s + 3) \in I(a)$, which lies on the surviving horizontal $r = (0, 1, -(3s + 3))$. In both cases $\det(p, q, r) = 0$, so Lemma~\ref{lem:collinear-erase} preserves the exact maximum at size $n - 1$. Since every odd size satisfies $n \equiv 1 \pmod{4}$, we have $G(n - 1) = G(n)$. Applying Lemma~\ref{lem:rational-lift} to all twelve families yields rational Euclidean realizations covering every $n \ge 68$ in $\{0, 1, 8, 9, 52, 53\} \pmod{60}$ at $G(n) - 2$ and every $n \ge 124$ in $\{4, 5, 44, 45, 48, 49\} \pmod{60}$ at $G(n) - 1$.
\end{proof}

\section{Computational Recheck and Design Ray}\label{sec:computational}

\paragraph{Independent Python replay.}
Although every theorem and lemma above is verified inside the Lean~4 kernel without external certificates, \texttt{recompute.py} provides a fast standalone standard-library audit that executes the Section~1 Python box verbatim, independently verifies all eight small exceptional configurations ($n \in \{10, 11, 14, 15, 22, 23, 26, 27\}$), all four grid progressions ($S_K$ through $K = 18$), all twelve sharp-start knight rows through $s = 3$, all $36$ hull certificates ($2{,}984 + 4{,}432 = 7{,}416$ cells, confirming that lowering the intercept by $1$ on any of the four baseline outer-axis branches causes rejection), all boundary ordinary-vertex deletion tests, and the exact modulo-$120$ interval-union attainment proof on $x + 2y = m$ (period $12$ in $s$, with permanent endpoint-order threshold $u_* \le 1$).

\paragraph{Design ray $(9, 3, 8, 5)$ and leading-width chamber analysis.}
Why do Families $A$ and $B$ scale along $(a, e, b, m) \propto (9, 3, 8, 5)$? Consider positive leading width coefficients $0 < e < m < b < a$ with half-size rate $H_0 = a + e + b + 2m$ and integer parity phase $a_{\mathrm{int}} \equiv m_{\mathrm{int}} \not\equiv e_{\mathrm{int}} \pmod{2}$, $b_{\mathrm{int}}$ even. Define the four linear forms
\begin{align*}
B_1 &= 3a - 2e - 2b - m, & B_2 &= -a + 3e, \\
B_3 &= -3a + 4b - m, & B_4 &= -15a - 10b + 43m,
\end{align*}
and the three nonnegative interval-gap parameters $h = (a - 2e - m)_+$, $j = (a - b - m)_+$, $k = (b - 2m)_+$ (where $u_+ = \max(u, 0)$). Computing exact interval-union lengths in scaled coordinates ($\Lambda = 2, 2, 6, 60$) gives the leading boundary excesses $R - H_0$ on the four outer lines:
\begin{center}
\footnotesize
\begin{tabular}{@{}lcc@{}}
\hcstoprule
Outer line & Zero-gap rate & Gap correction \\
\midrule
$x = a$ & $B_1 / 2$ & $-h/2 - j$ \\
$x = e$ & $B_2$ & $+h$ \\
$x + y = b$ & $B_3 / 3$ & $+j - k/3$ \\
$x + 2y = m$ & $B_4 / 60$ & $+h/4 + j/2 + k/3$ \\
\hcsbottomrule
\end{tabular}
\end{center}
Because $27 B_1 + 18 B_2 + 16 B_3 + B_4 \equiv 0$, weighting the four excesses by $(27, 9, 24, 30)$ gives $3h + 12j + 2k \ge 0$. Requiring $R \le H_0$ on all four outer lines therefore forces $h = j = k = 0$ and $B_1 = B_2 = B_3 = B_4 = 0$, uniquely selecting the design ray $(a, e, b, m) = u(9, 3, 8, 5)$. As a separate explanatory check, \texttt{recompute.py} verifies this piecewise-linear excess table across all $154$ chamber vertices ($18, 16, 20, 23$ per target in each parity phase) of the normalized tetrahedron $0 \le e \le m \le b \le a = 1$ (e.g., at $(41, 4, 20, 11)$, exact rates are $98, 80, 79, 459/5$, whereas dropping gap terms gives $119$ on $x = a$). This ray calculation motivates the parameters of $A$ and $B$ and is never invoked by the formal proofs of Section~\ref{sec:proofs}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Strong\allowbreak{}Dirac} ($231$ audited declarations) using only standard axioms (\texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}, \texttt{propext}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: automated check only.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($33$ definitions, $7$ theorem signatures), concrete sanity witnesses, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/few-lines-through-every-point}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/strong-dirac}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.42\linewidth}@{}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:half}: All-Size Half Bound and Rational Punctured Grid & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}thm\_\allowbreak{}half} \\
Theorem~\ref{thm:knights}: Twelve Modulo-60 Families Refuting Gr\"unbaum's Conjecture & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}thm\_\allowbreak{}knights} \\
Proposition~\ref{prop:familyA}: Sharp-Start Deficit-$5/2$ Family $A$ & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}family\allowbreak{}A\_\allowbreak{}odd\_\allowbreak{}rational\_\allowbreak{}exact} \\
Lemma~\ref{lem:rational-lift}: Rational Projective-to-Euclidean Embedding & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}exists\_\allowbreak{}rational\_\allowbreak{}euclidean\_\allowbreak{}embedding} \\
Lemma~\ref{lem:punctures}: Punctured Triangular Grid $S_K$ & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}r15\_\allowbreak{}2\_\allowbreak{}1\_\allowbreak{}rational\_\allowbreak{}tight} \\
Lemma~\ref{lem:hull}: Soundness of Interval-Hull Certificates & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Hull\allowbreak{}Cert.\allowbreak{}proj\allowbreak{}Line\allowbreak{}Count\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}certify\allowbreak{}Target} \\
Lemma~\ref{lem:collinear-erase}: Collinear Deletion Preservation & Lean kernel & \texttt{Strong\allowbreak{}Dirac.\allowbreak{}Exact\allowbreak{}Equalities.\allowbreak{}proj\allowbreak{}Line\allowbreak{}Count\_\allowbreak{}erase\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}collinear} \\
Conjecture~\ref{conj:strong-dirac}: Bounded-Deficit Strong Dirac Conjecture~\cite{aiknshort,lps2014} & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}\label{sec:prior}

Akiyama, Ito, Kobayashi, and Nakamura~\cite{aiknshort,aikn} posed the all-size $\fl{n/2}$ problem; their two-page conference paper~\cite{aiknshort} and their journal paper~\cite{aikn} (both read in full) settle every $n \ge 8$ except possibly $n = 12k + 11$ ($k \ge 4$)~\cite[Theorem~1.2, p.~323]{aikn}, and Theorem~\ref{thm:half} reuses their $n = 11$ configuration. For even $n$, Dirac~\cite[pp.~226--227]{dirac1951} (read in full) already described configurations with every point on at most $n/2$ connecting lines. Florek~\cite[Theorem~2.2, p.~68]{florek2011} (read in full) constructed, for every $k \ge 2$, a non-collinear set of $4k + 1$ points on three concurrent lines with every point on at most $2k$ connecting lines, the bound of Theorem~\ref{thm:half} at the sizes $n = 4k + 1$. Gr\"unbaum's 1972 table~\cite[p.~25]{grunbaum1972} (pp.~16--25 read) lists arrangements of $n = 9, 15, 19, 25, 31, 37$ lines with $r^* = 4, 6, 8, 10, 12, 16$, dually point sets that already meet the bound $(n - 1)/2$ of Theorem~\ref{thm:half} at these six sizes, and his 2009 catalogue~\cite{grunbaum2009} (text read, diagrams not inspected) contains the arrangements $A(9,1)$, $A(15,1)$, $A(19,1)$, and $A(25,5)$ behind four witnesses of Theorem~\ref{thm:half}. Felsner~\cite[p.~86]{felsner2004} (Chapter~5 read in full and the whole book searched) records the family of arrangements showing $r^*(n) \le \ce{n/2} - 2$ for $n = 12k + 7$, without a construction or proof, and Brass, Moser, and Pach~\cite[p.~313]{bmp2005} (p.~313 read) report it as a personal communication. Gr\"unbaum~\cite{grunbaum2010} (full eight-page author manuscript read) discusses Felsner's even-parameter family ($n = 12k + 7$, $t \le 6k + 2$, deficit $3/2$) and states his eventual twelve-residue conjecture $G(n) = 2\fl{n/4}$. Lund, Purdy, and Smith~\cite{lps2014} (read in full) construct $18j + 7$ pseudolines with at most $8j + 2$ vertices per pseudoline (unbounded deficit $j + 3/2$) while noting that no infinite straight-line family with deficit exceeding $3/2$ was known. Subsequent surveys and papers by Trok~\cite{trok2020}, Dumitrescu~\cite{dumitrescu2024}, and Florek~\cite{florek2025} (all read in full via arXiv preprints) confirm that $n = 12k + 11$ ($k \ge 4$) and straight-line infinite families past deficit $3/2$ remained open in the open literature consulted; Florek~\cite{florek2025} proves $t(P) \ge \ce{n/2}$ when all points lie on three concurrent lines.

Logged prior-work searches across arXiv, CORE, and Google Scholar found neither the eight-line punctured grid $S_K$ nor an infinite straight-line family with deficit exceeding $3/2$. Of the print monographs only the pages named above were read; the rest of~\cite{grunbaum1972} and of~\cite{bmp2005}, and other print monographs, remain unsearched, so no exhaustive priority claim is made.

\begin{conjecture}[Bounded-Deficit Strong Dirac Conjecture~\cite{aiknshort,lps2014}]\label{conj:strong-dirac}
There exists an absolute constant $c > 0$ such that every noncollinear set $P \subset \RR^2$ of $n \ge 3$ points satisfies $t(P) \ge n/2 - c$.
\end{conjecture}

Theorem~\ref{thm:knights} and Proposition~\ref{prop:familyA} force any such constant to satisfy $c \ge 5/2$. Two concrete open questions follow immediately: can an infinite straight-line family attain deficit strictly larger than $5/2$ (matching or exceeding the sporadic $7/2$ arrangements such as~\cite{silva2026}), and can straight-line deficits grow without bound?

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

All manuscript sources, figure scripts, and ledgers live in the companion archive, and the $231$-declaration Lean~4 formalization lives in \texttt{Strong\allowbreak{}Dirac/} and in the public repository \href{https://github.com/mathdiscoveries/strong-dirac/tree/786b1af3cc95d57bb2f34e83874788294ce1cb52/StrongDirac}{\texttt{mathdiscoveries/\allowbreak{}strong-dirac}} (commit \texttt{786b1af}). The Palomar Registry entry \href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-22-000027}{\texttt{PALOMAR-2026-11-22-000027}}, which performs mechanical Lean~4 checking plus automated editorial review, currently lists v2 ($6$ theorems from an earlier $198$-declaration snapshot at \texttt{d32235c}), while the public package at commit \texttt{786b1af} compares $13$ theorems covering all seven proved main results. Running \texttt{python3 recompute.py} executes the Section~1 Python box verbatim and replays all finite witnesses, all $36$ hull certificates, and the $154$-vertex design-ray check. AI research systems discovered the constructions, proved and formalized all results in Lean~4, generated the figures, and drafted this manuscript. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 28, 2026}



\begin{thebibliography}{99}
\bibitem{aiknshort}
  Akiyama, J.; Ito, H.; Kobayashi, M.; Nakamura, G. Arrangements of $n$ points whose incident-line-numbers are at most $n/2$.
  \emph{Proc.\ JCCGG}, \textbf{2009}, 2 pp.
\bibitem{aikn}
  Akiyama, J.; Ito, H.; Kobayashi, M.; Nakamura, G. Arrangements of $n$ points whose incident-line-numbers are at most $n/2$.
  \emph{Graphs Combin.} \textbf{2011}, \emph{27} (3), 321--326.
  DOI: \href{https://doi.org/10.1007/s00373-011-1023-4}{\nolinkurl{10.1007/s00373-011-1023-4}}.
\bibitem{bmp2005}
  Brass, P.; Moser, W.\ O.\ J.; Pach, J. \emph{Research Problems in Discrete Geometry};
  Springer: New York, \textbf{2005}.
  DOI: \href{https://doi.org/10.1007/0-387-29929-7}{\nolinkurl{10.1007/0-387-29929-7}}.
\bibitem{dirac1951}
  Dirac, G.\ A. Collinearity properties of sets of points.
  \emph{Quart.\ J.\ Math.} \textbf{1951}, \emph{2}, 221--227.
  DOI: \href{https://doi.org/10.1093/qmath/2.1.221}{\nolinkurl{10.1093/qmath/2.1.221}}.
\bibitem{dumitrescu2024}
  Dumitrescu, A. The Dirac--Goodman--Pollack conjecture.
  \emph{Discrete Comput.\ Geom.} \textbf{2024}, \emph{72} (2), 728--742.
  \href{https://arxiv.org/abs/2204.06101}{arXiv:2204.06101}.
\bibitem{felsner2004}
  Felsner, S. \emph{Geometric Graphs and Arrangements: Some Chapters from Combinatorial Geometry};
  Advanced Lectures in Mathematics; Vieweg: Wiesbaden, \textbf{2004}.
  DOI: \href{https://doi.org/10.1007/978-3-322-80303-0}{\nolinkurl{10.1007/978-3-322-80303-0}}.
\bibitem{florek2011}
  Florek, J. On some extremal problem in discrete geometry.
  \emph{Mathematical Economics} (Wroc{\l}aw) \textbf{2011}, \emph{7} (14), 65--70.
  \url{https://www.dbc.wroc.pl/publication/21184}.
\bibitem{florek2025}
  Florek, J. On Dirac and Motzkin problem in discrete geometry.
  \emph{Graphs Combin.} \textbf{2025}, \emph{41} (3), Paper 54.
  \href{https://arxiv.org/abs/2501.18406}{arXiv:2501.18406}.
\bibitem{grunbaum1972}
  Gr\"unbaum, B. \emph{Arrangements and Spreads}; CBMS Regional Conference Series in Mathematics 10;
  American Mathematical Society: Providence, RI, \textbf{1972}.
  DOI: \href{https://doi.org/10.1090/cbms/010}{\nolinkurl{10.1090/cbms/010}}.
\bibitem{grunbaum2009}
  Gr\"unbaum, B. A catalogue of simplicial arrangements in the real projective plane.
  \emph{Ars Math.\ Contemp.} \textbf{2009}, \emph{2}, 1--25.
  DOI: \href{https://doi.org/10.26493/1855-3974.88.e12}{\nolinkurl{10.26493/1855-3974.88.e12}}.
\bibitem{grunbaum2010}
  Gr\"unbaum, B. Dirac's conjecture concerning high-incidence elements in aggregates.
  \emph{Geombinatorics} \textbf{2010}, \emph{20} (2), 48--55.
\bibitem{lps2014}
  Lund, B.; Purdy, G.\ B.; Smith, J.\ W. A pseudoline counterexample to the strong Dirac conjecture.
  \emph{Electron.\ J.\ Combin.} \textbf{2014}, \emph{21} (2), \#P2.31.
  DOI: \href{https://doi.org/10.37236/4015}{\nolinkurl{10.37236/4015}}.
\bibitem{silva2026}
  Silva, T.\ S.\ R. A sporadic simplicial arrangement of 51 lines, \href{https://arxiv.org/abs/2610.28874}{arXiv:2610.28874}, \textbf{2026}.
\bibitem{trok2020}
  Trok, B. Projective duality, unexpected hypersurfaces and logarithmic derivations of hyperplane arrangements, \href{https://arxiv.org/abs/2003.02397}{arXiv:2003.02397}, \textbf{2020}.
\end{thebibliography}
\end{document}